\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Limits of commuting patterns in finite groups},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\E}{\mathbb E}

\newcommand{\F}{\mathcal F}

\newcommand{\FF}{\mathbb F}
\newcommand{\cp}{\operatorname{cp}}
\newcommand{\ind}{\mathbf 1}

\newcommand{\TV}{\mathrm{TV}}

\begin{document}
\title{Limits of commuting patterns in finite groups}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 27, 2026}
\thanks{\textbf{AI disclosure.} OpenAI Codex generated this entire paper under the contributor's supervision, including the mathematical arguments, proofs and \LaTeX{} source.
It also carried out the literature search, internal proof checks and computational tests.}

\begin{abstract}
    Label the vertices of a graph independently and uniformly by elements of a finite group.
    We classify the joint limits, as the group varies, of the probabilities that the labels commute along all edges.
    Every nonzero limit comes from one finite group by retaining vertices with probability $1/d$ and edges with probability $1/m$, independently, for positive integers $d,m$.
    These integers are unique and the number of their prime factors, counted with multiplicity, gives the Cantor--Bendixson rank.
    A finite form of the reduction decides whether a prescribed rational vector for finitely many graphs occurs or is a limit, and computes its rank in the latter case.
    For a single edge every positive limit occurs by a theorem of Browning.
    For both connected graphs on three vertices the value $1/8$ is a limit and never occurs.
    We also characterize the groups for which the probability for a clique on $k\ge3$ vertices exceeds $2^{-k}$.
    For binary Heisenberg groups we compute the exact total variation distance from the independent edge model for samples of arbitrary size.
\end{abstract}

\maketitle

\section{Introduction}

How much does the limiting probability that two elements commute tell us about the joint behavior of many pairs?
For instance, take groups in which the commuting probability tends to $1/4$.
One possibility is that almost all commuting pairs come from an abelian subgroup of index two.
Another is that all pairs in a fixed sample behave asymptotically like independent trials of probability $1/4$.
The limiting probability for two edges sharing a vertex is $1/8$ in the first case and $1/16$ in the second.
We show that two independent operations of this kind, applied to the commuting relation of a single finite group, give all nonzero limits.

All groups used for sampling are finite.
Let $F$ be a finite simple graph with at least one edge.
Discard isolated vertices, and write $v(F)$ and $e(F)$ for the resulting numbers of vertices and edges.
Take independent uniform random variables $x_i$ in $G$, one at each vertex, and put
$$
    t_F(G)=\Pr\big([x_i,x_j]=1\text{ for every }ij\in E(F)\big),
    \qquad [x,y]=x^{-1}y^{-1}xy .
$$
The variables may coincide and the center is included.
Write $\cp(G)=t_{K_2}(G)$, $P_k(G)=t_{K_k}(G)$ for $k\ge2$ and $P_1(G)=1$.
Write $S_j=K_{1,j}$ for the star with $j$ leaves.
In particular $S_2$ is the path on three vertices.

Let $T(G)=(t_F(G))_F$, indexed by isomorphism types, and let $X$ be the closure of these profiles in the product of unit intervals.
This is a compact metrizable space.
The profile determines the law of the graph of all commuting pairs on each finite sample by inclusion and exclusion, with probability one for the empty set of conditions.
For positive integers $d,m$ define
$$
    (D_{d,m}x)_F=d^{-v(F)}m^{-e(F)}x_F .
$$

\begin{theorem}\label{th:limits}
    We have
    \begin{equation}\label{eq:classification}
        X=\{0\}\cup\{D_{d,m}T(H): d,m\ge1,\ H\text{ finite}\}.
    \end{equation}
    In a nonzero profile $d,m$ and $T(H)$ are unique.
    For each $y\in X$ there is a neighborhood of $y$ in which every finite group profile distinct from $y$ exceeds $y$ strictly on every coordinate.
\end{theorem}

In the model for $D_{d,m}T(H)$ keep each vertex active with probability $1/d$.
Give active vertices independent uniform labels from $H$.
Among pairs of active vertices with commuting labels keep each edge with probability $1/m$.
All the retention trials are independent.
Inactive vertices stay in the sample as isolated vertices.
This is a finite step graphon description of the limit.
The group realizing the residual profile need not be unique, since an abelian direct factor has no effect.

For any nonempty family $\F$ of test graphs let $X_\F$ be the projection of $X$ to these coordinates and let $T_\F$ denote the corresponding restricted profile.
Use the same notation $D_{d,m}$ on a restricted family.
Write $Y'$ for the set of accumulation points of a compact space $Y$.
Starting with $Y^{(0)}=Y$, iterate this operation, taking intersections at limit ordinals.
The rank of a point is the stage at which it is isolated.
Let $\Omega(n)$ count prime factors with multiplicity, with $\Omega(1)=0$.

\begin{theorem}\label{th:ranks}
    For every nonempty $\F$ and integer $r\ge0$,
    \begin{equation}\label{eq:ranks}
        X_\F^{(r)}
         =\bigcup_{\Omega(d)+\Omega(m)=r}D_{d,m}X_\F,
        \qquad X_\F^{(\omega)}=\{0\}.
    \end{equation}
    In particular, the rank of a nonzero point is the largest $\Omega(d)+\Omega(m)$ over its representations in \eqref{eq:classification} restricted to $\F$.
    For each single graph $F$ the attained values in decreasing order have order type $\omega^\omega$.
\end{theorem}

The ranks can change under projection.
For example $D_{2,2}T(1)$ has rank two, while its edge coordinate $1/8$ has rank three in the edge space.
Our proof gives a decision procedure even when representations coincide.

\begin{theorem}\label{th:algorithm}
    Given a finite nonempty list $\F$ of graphs and a rational vector $y$, one can decide whether $y=T_\F(G)$ for some finite group $G$ and whether $y\in X_\F$.
    In the latter case one can compute its rank.
    A single prescribed positive rational value of $t_F(G)$ gives a computable bound on $[G:Z(G)]$ and a finite list of all possible full profiles, specified by finite groups.
\end{theorem}

The bounds in the algorithm are very large.
The key is that the error in a finite approximation can be prescribed as a function of the size of the table it produces.
There is also a way to recover the two integers without inspecting general graphs.

\begin{theorem}\label{th:sparse}
    Fix an infinite set $I$ of integers at least two.
    If $P_j(G_i)$ converges as $i\to\infty$ for each fixed $j\in I$, then it converges for every $j$.
    The same assertion holds with the star probabilities $t_{S_j}$ in place of the clique probabilities, including convergence for $j=1$.
    In either case the given limits determine all limits in that family and, in the nonzero case, the parameters $d,m$ of every full subsequential limit.
\end{theorem}

For one edge Browning proved that every positive limit is attained.
Both connected graphs on three vertices behave differently.

\begin{theorem}\label{th:holes}
    The value $1/8$ is a limit of $t_{S_2}(G)$ and is never attained.
    For each $k\ge3$ the value $2^{-k}$ is a limit of $P_k(G)$ and is never attained.
    For $k\ge4$ we have $P_k(G)>2^{-k}$ exactly when $G$ has an abelian subgroup of index at most two.
    For $k=3$ we have $P_3(G)>1/8$ exactly when at least one of the following is true.
    \begin{enumerate}
        \item $G$ has an abelian subgroup of index at most two.
        \item $|G'|=2$.
        \item $G/Z(G)\simeq C_3\times C_3$.
    \end{enumerate}
\end{theorem}

Here $C_a$ is cyclic of order $a$ and $G'$ is the derived subgroup.
The nonattainment proofs in Sections~\ref{sec:cliques} and~\ref{sec:path} are elementary and independent of the decision procedure.
Section~\ref{sec:tv} returns to the independent edge limit.
For the binary Heisenberg group of order $2^{2n+1}$, the error in total variation on $k\ge2$ sampled vertices is of order $\min\{1,2^{k-2n}\}$.
Theorem~\ref{th:tv} gives its exact value.

\subsection*{Related work}
Eberhard \cite{Eb2015Comm} proved rationality and one-sided convergence for the commuting probability and studied the derived sets.
Browning \cite[Theorems~1.2, 1.3, 4.1 and~5.2]{Br2023Comm} proved the remaining closure assertion in Joseph's conjectures and determined the order type and derived sets for pairs.
We follow his decomposition and commutator equidistribution argument.
For a graph one must retain the subgroup index and the size of the derived subgroup separately.
The decoupling of the edge conditions uses a character on one edge after the variables off that edge have been fixed.
We give a quantitative version with an adjustable error and a simultaneous one-sided bound.

References to numbered results below use the versions listed in the bibliography, with preprint numbering where both versions are listed.
The study of commuting tuples includes the estimates of Erd\H{o}s and Straus \cite[Section~2]{ErSt1976} and the multiple commutativity degree in Rezaei, Niroomand and Erfanian \cite[Proposition~2.4]{ReNiEr2012}.
The Dirichlet series of Torres-Giese \cite[Proposition~4.2]{ToGi2010} specializes to the clique probabilities.
For a fixed group, Levit and Shwartz \cite[Theorem~4.18 and Corollary~4.22]{LeSh2026Spectrum} give a finite spectrum and recovery from infinitely many clique sizes.
They also give the prime index formula, recall the sharp general upper bound and compute a large rank limit for Heisenberg groups \cite[Corollary~4.17, Theorem~5.10 and Remark~7.17]{LeSh2026Higher}.
Theorem~\ref{th:sparse} allows the group to vary.

For the star $S_j$ the probability is the number of simultaneous conjugacy classes on $G^j$ divided by $|G|^j$, by orbit counting.
For $K_{j+1}$ one restricts the same action to commuting tuples.
See Kaur, Prajapati and Prasad \cite[(1)--(3) and Section~5]{KaPrPr2021}, Sharma and Singh \cite[Theorem~3.1]{ShSi2020} and Schroeder \cite[Example~2.3]{Sc2026Classes}.
In particular the two families of probabilities need not determine each other.
More generally $|G|^{v(F)}t_F(G)$ counts homomorphisms from the right-angled Artin group of the graph with isolated vertices removed.
For other choices of what to vary, Card\'o \cite{Ca2026Spectrum} studies equations in a fixed finite algebra, and Blanchi \cite[Theorem~A]{Bl2026Words} compares groups using systems of arbitrary words with a fixed number of equations.
Here each coordinate fixes a graph of commuting relations and the target group varies.

\section{A finite reduction with prescribed accuracy}\label{sec:finite}

We first record a bound which holds for all graphs at once.
It will make an approximation exact when the target probability has small enough denominator.

\begin{lemma}\label{lem:sign}
    Let $A\le G$ have index $d$ and let $W\lhd A$ have order $m$.
    For every test graph $F$,
    \begin{equation}\label{eq:oneside}
        t_F(G)\ge d^{-v(F)}t_F(A)
                  \ge d^{-v(F)}m^{-e(F)}t_F(A/W).
    \end{equation}
    The first inequality is strict if $d>1$, and the second is strict if $m>1$.
\end{lemma}

\begin{proof}
    Restrict all labels to $A$.
    If $A$ is proper, putting the same element outside $A$ at every vertex gives an additional successful assignment.

    In $A$ impose all conditions modulo $W$ and then replace them one at a time by actual commutation.
    For the edge with labels $x,y$ fix every label except $x$.
    Provided the conditions away from $x$ hold, the allowed $x$ form a subgroup $U$, an intersection of centralizers and inverse images of centralizers.
    It contains the identity and the $U$-orbit of $y$ under conjugation lies in $yW$.
    The extra condition therefore costs a factor $[U:C_U(y)]\le m$.
    When all fixed labels are the identity this factor is one.
    This event has positive probability at every step.
\end{proof}

For $k\ge2$ write $\mathcal L_k(G)$ for the law of the graph on $k$ numbered vertices obtained from independent labels.
Write $\mathcal L_k(d,m,H)$ for the law in the model following Theorem~\ref{th:limits}.
We use total variation distance, the supremum of probability differences over events.

\begin{proposition}\label{prop:finite}
    Let $0<\epsilon\le1$ and let $k(b)\ge2$ and $\eta(b)>0$ be functions of a positive integer $b$, with integer $k(b)$.
    There is a bound $B$ such that every $G$ with $\cp(G)\ge\epsilon$ has subgroups
    $$
        W\lhd A,\qquad R\le A\le G,\qquad W\le R,\qquad R/W\le Z(A/W)
    $$
    with the following properties.
    Put $d=[G:A]$, $j=[G:R]$, $m=|W|$, $H=A/W$ and $b=jm$.
    Then $b\le B$ and
    \begin{equation}\label{eq:variation}
        \|\mathcal L_{k(b)}(G)-\mathcal L_{k(b)}(d,m,H)\|_{\TV}<\eta(b).
    \end{equation}
    For rational $\epsilon$ and computable $k,\eta$ with rational values the bound is computable.
    In all cases \eqref{eq:oneside} holds for every graph, and $d=m=1$ implies $[G:Z(G)]\le b$.
\end{proposition}

We give details of the size control in three steps.
The starting point is the version of P.~M.~Neumann's theorem in Eberhard \cite[Theorem~2.4]{Eb2015Comm}.
The following adaptation of that proof avoids the need for an effective form of Schur's theorem.

\begin{lemma}\label{lem:start}
    If $\cp(G)\ge\epsilon$, there is a normal $K$ with $K'\le Z(K)$ and with $[G:K]$ and $|K'|$ bounded by computable functions of rational $\epsilon>0$.
\end{lemma}

\begin{proof}
    Let $L$ be generated by the symmetric conjugation-invariant set $U$ of elements with conjugacy classes of size at most $2/\epsilon$.
    The average of the reciprocal class size is $\cp(G)$, so $|U|\ge\epsilon|G|/2$.
    On a shortest word in $U$, the prefixes of lengths $0,3,6,\ldots$ give disjoint left translates of $U$.
    Thus each element of $L$ is a product of at most $\lceil6/\epsilon\rceil$ elements of $U$.
    Its class in $L$ has size at most $M=\lceil2/\epsilon\rceil^{\lceil6/\epsilon\rceil}$, by intersecting centralizers.

    There are at most $r=M^2$ commutator values in $L$.
    Indeed for a pair $x,y$ one may first replace $x$ by any $x'\in C_L(y)x$, then $y$ by any $y'\in C_L(x')y$, without changing the commutator.
    This gives at least $|L|^2/M^2$ pairs for each value.
    Take $K=C_L(L')$.
    The action on the commutator values gives $[L:K]\le r!$, and $K$ is normal in $G$.
    Its derived subgroup lies in $Z(K)$.
    Each commutator of elements of $K$ has order at most $r$ since all its powers are again commutators in $K$.
    Consequently $|K'|\le r^r$.
\end{proof}

We next isolate the joint estimate for a fixed choice of subgroups.
Suppose $K\lhd G$, $W=K'\le Z(K)$, $K\le A\le G$ and
$$
    V=K/W,\qquad R/W=C_V(A)
$$
where $A$ acts by conjugation.
For a character $\chi$ of the abelian group $W$ put
$$
    B_\chi=\{u\in R:\chi([u,w])=1\ \text{for all }w\in R\}.
$$
The commutator is multiplicative in each variable on $K$, so $B_\chi$ is a subgroup.

\begin{lemma}\label{lem:fourier}
    Put $d=[G:A]$, $m=|W|$ and $H=A/W$.
    Suppose that for some $T\ge1$
    \begin{equation}\label{eq:tests}
        [V:C_V(x)]>T\quad(x\notin A),\qquad
        [R:B_\chi]>T\quad(\chi\ne1).
    \end{equation}
    For $k\ge2$ and $l=\binom{k}{2}$,
    $$
        \|\mathcal L_k(G)-\mathcal L_k(d,m,H)\|_{\TV}
        \le (2l+m^l)/T .
    $$
\end{lemma}

\begin{proof}
    For a label $x\notin A$, its centralizer in each coset of $K$ is empty or has size $|C_K(x)|$.
    The image of $C_K(x)$ in $V$ is contained in $C_V(x)$.
    Thus the probability that a second uniform label commutes with $x$ is at most $1/T$.
    Erasing all edges incident to labels outside $A$ changes the graph with probability at most $2l/T$.

    Membership in $A$ now gives the independent activation trials.
    Conditional on the active set, expose the $R$-coset of each active label.
    Since $R/W$ is central in $A/W$, these cosets determine which pairs commute modulo $W$.
    Their graph has exactly the law obtained by using uniform labels in $H$ before the final edge trials.
    Suppose there are $s$ such pairs, oriented once each.
    We compare the joint law of their commutators in $W^s$ with the uniform law.

    On one of these pairs, write the labels as $au,bv$ with $u,v\in R$.
    We have
    \begin{equation}\label{eq:comm}
        [au,bv]=[a,b][a,v][u,b][u,v].
    \end{equation}
    Indeed all four commutators belong to $W$, which is centralized by $R$.
    The identity follows by moving the factors past one another, and the middle two terms are homomorphisms of their respective variables.
    Centrality of $W$ in $A$ is unnecessary.

    Consider any nontrivial character of $W^s$ and choose a pair where its component $\chi$ is nontrivial.
    Fix the random variables off this pair.
    Since no other edge uses both endpoints, the conditional Fourier coefficient, up to a constant of modulus one, is
    $$
        \E_{u,v\in R}\alpha(u)\beta(v)\chi([u,v])
    $$
    with one-dimensional characters $\alpha,\beta$ of $R$.
    Averaging first in $v$ gives zero unless $\chi([u,\cdot])=\beta^{-1}$.
    Such $u$ form an empty set or a coset of $B_\chi$.
    This proves a bound $1/T$ uniform in the exposed variables, extending the single commutator estimate in \cite[Lemma~3.3]{Br2023Comm}.
    Fourier inversion bounds the error at each point by $1/T$, hence the total variation by $m^s/T$.
    Testing each component for equality to the identity can only decrease this distance.
    Under the uniform law these tests are independent with success probability $1/m$.
    The estimate also holds for $s=0$ or $m=1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:finite}]
    Start with Lemma~\ref{lem:start}, setting $A=K$.
    At each stage define $W,V,R$ as above, put $j=[G:R]$, $m=|W|$ and $b=jm$, and take
    $$
        l=\binom{k(b)}2,\qquad
        T=1+\left\lceil(2l+m^l)/\eta(b)\right\rceil .
    $$
    If the first test in \eqref{eq:tests} fails, adjoin a failing $x$ to $A$.
    The new fixed subgroup in $V$ is the intersection of the old one with $C_V(x)$.
    The new $j$ is at most $jT$.

    If the first test holds but the second fails, replace $K$ by the core of $B_\chi$ in $G$ for a failing character, and restart with $A$ equal to this new $K$.
    The coset action bounds the new index by $(jT)!$.
    The new derived subgroup is contained in $\ker\chi<W$ and remains central in the new $K$.
    Thus $m$ strictly decreases.
    At a restart the new $j$ equals the new index since $K$ acts trivially on its abelianization.

    Between restarts $[G:A]$ strictly decreases at every enlargement.
    To compute a uniform bound, start with the finite ranges for $m$ and $[G:K]$ from Lemma~\ref{lem:start}.
    For each possible initial state allow at most $[G:K]$ enlargements and use every integer $j'$ up to $jT$ at each enlargement.
    At any stage allow a restart with any smaller positive $m$ and index up to $(jT)!$.
    This gives a finite tree of possibilities by induction on $m$.
    Its largest $jm$ suffices, even for functions with no monotonicity.
    For arbitrary real tolerances only finiteness is needed.
    When both tests hold, Lemma~\ref{lem:fourier} proves \eqref{eq:variation}.
    The remaining assertions follow from Lemma~\ref{lem:sign} and $R/W\le Z(A/W)$.
\end{proof}

\section{Joint limits and ranks}\label{sec:joint}

We apply the adjustable error to neighborhoods in a product space.
For a family $\F$ as in Theorem~\ref{th:ranks} choose a metric
$$
    \rho(x,y)=\sum_{F\in\F} w_F|x_F-y_F|
$$
with positive weights of sum one.
In this section a model means a vector $D_{d,m}T_\F(H)$.

\begin{lemma}\label{lem:local}
    For every nonzero $y\in X_\F$ there is a neighborhood $U_y$ such that each $T_\F(G)\in U_y$ admits subgroups as in Proposition~\ref{prop:finite} with
    $$
        D_{d,m}T_\F(A/W)=y .
    $$
    The integer $b$ is bounded in this neighborhood.
    In particular, $y$ is a model.
    Whenever $T_\F(G)\ne y$ in this neighborhood, all its coordinates are strictly greater than those of $y$.
\end{lemma}

\begin{proof}
    One positive coordinate bounds $\cp(G)$ away from zero in a neighborhood of $y$, since $t_F(G)\le\cp(G)$.
    Fix such a lower bound $\epsilon$.
    For each $b$ there are only finitely many models with $d,m,[H:Z(H)]\le b$.
    Indeed the commuting table on the equally likely cosets of the center determines every probability.
    Let $\delta(b)>0$ be the minimum distance from $y$ to the models on this list different from $y$, taking one for an empty list.
    Choose $k(b)$ so that the weights of graphs with more than $k(b)$ vertices sum to less than $\delta(b)/4$.
    Apply Proposition~\ref{prop:finite} with $\eta(b)=\delta(b)/4$.
    It yields a model on the list for $b$ at distance less than $\delta(b)/2$ from $T_\F(G)$.
    Since $b\le B$, requiring
    $$
        \rho(T_\F(G),y)<\tfrac12\min_{1\le b\le B}\delta(b)
    $$
    forces this model to equal $y$.
    Such finite group profiles exist by density.
    A different profile requires $dm>1$, so Lemma~\ref{lem:sign} proves strictness.
\end{proof}

We give realizations of both factors.
Throughout, direct products of groups multiply all the probabilities coordinatewise.

\begin{proof}[Proof of Theorem~\ref{th:limits}]
    Lemma~\ref{lem:local} gives necessity and the neighborhood assertion at nonzero points.
    All finite group probabilities are positive, and direct powers of a nonabelian group tend to the zero profile.

    For $d>1$ take a finite field $\FF_q$ containing a scalar of order $d$.
    For instance take $q=p^{\varphi(d)}$ with $p$ prime to $d$, using Euler's totient.
    In the semidirect product $\FF_q^n\rtimes C_d$ defined by that scalar, the additive subgroup is abelian and the centralizer there of any outside element is trivial.
    Thus the probability that a given outside element commutes with a uniform label is at most $q^{-n}$.
    By a union bound the limit is $d^{-v(F)}$ for every $F$.

    For a prime $p$ take triples $(u,v,z)$ in $\FF_p^n\times\FF_p^n\times\FF_p$ with multiplication
    $$
        (u,v,z)(u',v',z')=(u+u',v+v',z+z'+u\cdot v').
    $$
    The last coordinate of the commutator is $u\cdot v'-u'\cdot v$.
    The derived group is the last factor and for every nontrivial character its radical has index $p^{2n}$.
    Lemma~\ref{lem:fourier}, with $K=A=G$, now gives the limit $p^{-e(F)}$, including in characteristic two.
    Taking one copy per prime factor of $m$, with repetitions, and multiplying by the first construction and $H$ realizes \eqref{eq:classification}.
    An empty product contributes one.

    For uniqueness write $x=D_{d,m}T(H)$.
    Then
    \begin{equation}\label{eq:recover}
        \lim_{r\to\infty} x_{K_r}^{1/\binom r2}=1/m,\qquad
        \lim_{r\to\infty}\sum_{a=1}^r(-1)^{a+1}\binom ra x_{S_a}=1/d .
    \end{equation}
    In the first limit use $|H|^{-r}\le P_r(H)\le1$.
    The second expression is the probability that a specified vertex has some neighbor among $r$ others.
    Conditional on an active center and its label, each independent trial succeeds with probability at least $1/(dm|H|)$, by the identity label.
    Division gives $T(H)$.
\end{proof}

For the rank calculation it is essential that one factor can be introduced while changing every coordinate.
Both constructions above give strict approximation from above by Lemma~\ref{lem:sign}.

\begin{proof}[Proof of Theorem~\ref{th:ranks}]
    Write $Y=X_\F$.
    By compactness, $Y$ is the closure of the finite group profiles on $\F$.
    The classification gives $D_{d,m}Y\subseteq Y$.
    We first prove
    $$
        Y'=\bigcup_{p\ \mathrm{prime}}\big(D_{p,1}Y\cup D_{1,p}Y\big).
    $$
    A sequence of distinct points converging to a nonzero point has, after passage to a subsequence, representations with the same $d,m$.
    Indeed each coordinate is bounded above by $1/(dm)$.
    If $dm>1$, split off a prime.
    Otherwise apply Lemma~\ref{lem:local} to the distinct finite group profiles.
    It provides a representation of the limit with $dm>1$, since $d=m=1$ would give equality with a term of the sequence.
    Conversely, approximate a single prime factor by the corresponding groups constructed above, retaining the other factors.
    Strictness gives a sequence of points different from the limit.
    Zero is an accumulation point by direct powers.

    Each $D_{d,m}$ is a homeomorphism onto its image.
    The unions in \eqref{eq:ranks} are locally finite off zero by the same coordinate bound.
    There one can take derivatives term by term, giving the induction on $r$.
    Zero stays nonisolated in each finite stage since even a single scaled copy of $Y$ contains nonzero points approaching zero.
    Finally $dm\ge2^r$ on the $r$-th level.
    This proves \eqref{eq:ranks} and the assertion about the largest number of prime factors.

    For a single graph let $Y$ denote its compact set of values and $S$ the attained subset.
    There is no strictly increasing sequence in $Y$.
    Otherwise we could choose finite group values arbitrarily close to its terms, strictly increasing to the same positive limit, contrary to Lemma~\ref{lem:local}.
    Thus decreasing order is a well-order.

    We include the order type argument because $S$ can omit positive limit points.
    A compact subset of $Y$ of finite maximal rank $r$ has decreasing order type less than $\omega^{r+1}$.
    For $r=0$ it is finite.
    Otherwise the points of rank $r$ are finite in number.
    At each such point there is a gap on its lower side by the absence of increasing sequences.
    Cut in the gaps and exhaust the parts approaching each such point from above by successive compact pieces avoiding the points of rank $r$.
    The cuts can be made outside the set since it is countable.
    Each piece has type less than $\omega^r$ by induction, so the pieces at one point have total type at most $\omega^r$ before that point is included.
    This gives the asserted bound.
    On a compact interval away from zero the ranks are bounded by \eqref{eq:ranks}.
    Cutting in gaps down to zero gives type at most $\omega^\omega$ for $Y\setminus\{0\}$.

    Conversely, in every neighborhood of a point of rank at least $r$, the dense set $S$ has order type at least $\omega^r$ for finite $r$.
    For $r=0$ use density.
    At the next step choose a decreasing sequence of points of rank at least $r$ tending to the given point and take successively ordered disjoint neighborhoods inside the original one.
    Summing the inductive bounds gives $\omega^{r+1}$.
    Applying this at zero for every finite $r$ completes the proof.
\end{proof}

\section{Exact values and sparse observations}\label{sec:algorithm}

We first turn a bound on the central index into a finite search.
A central extension may have a very large center even if its commuting table is small.
The following argument replaces the central factor while preserving the table.

\begin{lemma}\label{lem:table}
    If $[G:Z(G)]=n$, there is a group of order at most $n^{n^2+1}$ with profile $T(G)$.
\end{lemma}

\begin{proof}
    Put $Q=G/Z(G)$ and use additive notation for central factors.
    A section taking the identity to the identity gives a normalized cocycle $f(a,b)$ on $Q$ with values in $Z(G)$.
    For commuting $a,b$ the lifts commute precisely when $f(a,b)=f(b,a)$.

    Let $U$ be the abelian group on generators $u(a,b)$, $a,b\in Q$, with the relations
    $$
        u(1,b)=u(a,1)=0,\qquad
        u(a,b)+u(ab,c)=u(b,c)+u(a,bc).
    $$
    There is a homomorphism $\partial$ to the free abelian group on $e_a$, $a\ne1$, with $e_1=0$, given by
    $$
        \partial u(a,b)=e_a+e_b-e_{ab}.
    $$
    Put $s_a=\sum_c u(a,c)$.
    Summing the relations gives $nu(a,b)=s_a+s_b-s_{ab}$.
    Hence multiplication by $n$ factors through $\partial$, by sending $e_a$ to $s_a$.
    In particular the torsion subgroup $L$ of $U$ is killed by $n$.
    By the structure theorem for finitely generated abelian groups it is a direct summand of order at most $n^{n^2}$.
    Fix a projection $\pi:U\to L$.

    The rule $u(a,b)\mapsto f(a,b)$ defines a homomorphism $\phi:U\to Z(G)$.
    Take the central extension on $Q\times \phi(L)$ given by the cocycle $\phi\pi u$.
    For commuting $a,b$, the difference $u(a,b)-u(b,a)$ lies in $\ker\partial$, hence in $L$.
    Its value under $\phi\pi$ is exactly its value under $\phi$.
    For noncommuting $a,b$ no lifts commute.
    Thus the two tables on the uniform labels from $Q$ coincide.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:algorithm}]
    Consider first an exact value $t_F(G)=a/q>0$ with integers $a,q>0$.
    We may suppose $a\le q$.
    Put $v=v(F)$ and $e=e(F)$.
    In Proposition~\ref{prop:finite} take
    $$
        \epsilon=a/q,\qquad k(b)=v,\qquad
        \eta(b)=1/(2q b^{v+e}).
    $$
    The model coordinate is a rational with denominator dividing $j^v m^e$.
    Indeed each label in the model before the edge trials can be sampled by choosing one of the $j$ cosets of $R$ in $G$.
    Membership in $A$ and commutation modulo $W$ of the active labels are determined by these choices.
    A difference from $a/q$ would be at least $1/(q j^v m^e)$, contradicting \eqref{eq:variation}.
    Equality forces $d=m=1$ by strictness in Lemma~\ref{lem:sign}.
    This proves the computable bound $[G:Z(G)]\le B$.
    In fact the same argument gives a computable interval immediately below $a/q$ containing no attained value, by starting with $\epsilon=a/(2q)$ and requiring the input to differ from $a/q$ by less than $1/(2q B^{v+e})$.

    By Lemma~\ref{lem:table} we can now enumerate multiplication tables of order at most $B^{B^2+1}$ and test all prescribed coordinates, using just one of them for the bound.
    This gives a finite list representing every possible full profile, allowing repetitions.
    For membership in the closure first handle zero, of rank $\omega$, and reject mixed zero and positive coordinates or entries outside $[0,1]$.
    For a positive vector only finitely many $d,m$ are possible since each entry is at most $1/(dm)$.
    Test the exact vector obtained by undoing each scaling, and use Theorem~\ref{th:ranks} to take the maximum over the successful choices.
    Exact group profiles have no zero entry.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sparse}]
    Pass to any subsequence converging in $X$.
    If any given limit is zero, every such subsequential limit is zero by Theorem~\ref{th:limits}.
    Otherwise each is $D_{d,m}T(H)$.
    We use the fact that a finite sum of exponentials $\sum_i c_i\lambda_i^j$ with distinct positive bases is determined by its values for $j\in I$.
    For the difference of two sums divide by the largest base with nonzero coefficient raised to the $j$-th power, and let $j$ tend to infinity along $I$.

    For cliques the $j$-th value is $m^{-\binom j2}d^{-j}P_j(H)$.
    The first limit in \eqref{eq:recover} still recovers $m$ along $I$.
    Removing its factor leaves an exponential sum valid for $j\ge1$.
    Indeed the commuting tuples are the union of $A^j$ over the maximal abelian subgroups $A$ of $H$.
    Inclusion and exclusion give bases $|\bigcap A|/(d|H|)$ over nonempty subfamilies.
    At $j=1$ the extrapolated sum equals $1/d$.

    For stars the sum is already
    $$
        \frac1{d|H|}\sum_{x\in H}
        \left(\frac{|C_H(x)|}{dm|H|}\right)^j .
    $$
    Its extrapolated value at zero is $1/d$ and its largest base is $1/(dm)$, attained by the identity with positive coefficient.
    These extrapolations evaluate formal sums outside the sample sizes used to define the profiles.
    Thus all convergent subsequences in $X$ give the same asserted data.
    Compactness proves the result.
\end{proof}

\begin{corollary}\label{cor:sparse}
    In each of the two infinite families in Theorem~\ref{th:sparse}, the rank of a nonzero restricted profile equals its rank in $X$.
\end{corollary}

\begin{proof}
    Every representation has the same two integers, so the maximum in Theorem~\ref{th:ranks} is their common prime factor count.
\end{proof}

\section{Small classes and clique probabilities}\label{sec:cliques}

The last two sections prove Theorem~\ref{th:holes}.
The construction with $d=2$, $m=1$ and trivial $H$ already gives $2^{-v(F)}$ as a limit for every graph.
If $G$ has an abelian subgroup of index at most two, \eqref{eq:oneside} shows that $t_F(G)>2^{-v(F)}$.
We may therefore exclude such groups in proving the remaining assertions.

For any group $G$ write $Z=Z(G)$, $n=[G:Z]$, $z=1/n$ and put
$$
    C_x=C_G(x),\quad j(x)=[G:C_x],\quad c_x=1/j(x).
$$
Write $S=\{x:j(x)\le2\}$, $s=|S|/|G|$, and
$$
    M(G)=t_{S_2}(G)=\E_x c_x^2 .
$$
A nonabelian group has $n\ge4$ since a cyclic central quotient forces commutativity.
In the absence of an abelian subgroup of index two it has $n\ge8$, since every noncyclic group of order below eight has a cyclic subgroup of index two.
The inverse image of a cyclic subgroup of $G/Z$ is abelian.

\begin{lemma}\label{lem:small}
    If $x,y\in S$ do not commute, then $c=[x,y]$ is a central involution and the sets of commutators of $x$ and of $y$ with $G$ both equal $\{1,c\}$.
    If $S$ generates a nonabelian $G$, then either $|G'|=2$, or
    $$
        n\ge16,\qquad s\le7/16,\qquad j(g)\text{ is a power of two for every }g\in G .
    $$
\end{lemma}

\begin{proof}
    The subgroup $C_x$ fixes both conjugates of $x$ and thus centralizes $c$.
    Similarly $C_y$ centralizes $c^{-1}$.
    These are distinct index two subgroups and generate $G$.
    Conjugation by $y$ interchanges the conjugates of $x$ and inverts $c$, proving the first assertion.

    If $S$ generates $G$, each noncentral element of $S$ has a noncommuting partner in $S$.
    All commutators of generators are central of order at most two.
    Thus $G'$ is elementary abelian and the class sizes are powers of two, since $[g,\cdot]$ is now a homomorphism.
    If $|G'|>2$, choose two pairs of generators with distinct nonidentity commutators $c$ and $d$.
    The pairs commute with each other, and each element of $S$ centralizes at least one pair, by the first assertion.
    The four commutator maps with the chosen generators give a surjection onto
    $\langle c\rangle^2\times\langle d\rangle^2$, as can be checked on those generators.
    The common centralizers of the pairs have index four each and their intersection has index sixteen.
    Their union contains $S$ and their intersection contains $Z$.
\end{proof}

We will also need the following consequence for the path.
We give its short proof to keep track of the exact threshold used below.

\begin{lemma}\label{lem:high}
    If $G$ is nonabelian and $M(G)\ge2/7$, then
    $$
        n\in\{4,6,16\},\qquad
        M(G)\in\{7/16,11/36,19/64\}
    $$
    in the corresponding order.
\end{lemma}

\begin{proof}
    If $S$ does not generate $G$, then $s\le1/2$ and
    $$
        M(G)\le z+(s-z)/4+(1-s)/9\le13/72+3/(4n).
    $$
    This forces $n\le7$.
    For $n=4$ the noncentral classes have size two, and for $n=6$ the quotient is the symmetric group on three letters.
    In the latter group all centralizers of nonidentity elements are cyclic, so commuting in the quotient lifts to commuting in $G$.
    The class sizes on its six cosets are $1,2,2,3,3,3$, giving $11/36$.

    If $S$ generates $G$ and $|G'|>2$, the first bound above with $z\le1/16$, $s\le7/16$ gives less than $2/7$.
    For $|G'|=2$ the derived group is central.
    The commutator induces a nondegenerate alternating form over $\FF_2$ on $G/Z$, since squares are central.
    Its dimension is even, by splitting off nondegenerate planes.
    Thus $n$ is a power of four and $M(G)=1/4+3/(4n)$, giving the remaining possibilities.
\end{proof}

\subsection*{Cliques on at least four vertices}
Conditioning on one label gives the familiar recurrence
\begin{equation}\label{eq:rec}
    P_j(G)=\E_x c_x^{j-1}P_{j-1}(C_x).
\end{equation}
For an arbitrary nonabelian group $P_2\le5/8$ and $P_3\le11/32$ by $z\le1/4$ and \eqref{eq:rec}.
Now assume there is no abelian subgroup of index at most two.
If $j(x)=2$, then $C_x$ is nonabelian.
The remaining noncentral elements have $c_x\le1/3$.
Consequently
\begin{align*}
    P_3(G)&\le z(1+z)/2+(1-z)5/32\le53/256,\\
    P_4(G)&\le z\,53/256+(1-z)11/256 .
\end{align*}
For $n\ge9$ this gives $P_4<1/16$.
At $n=8$ a centralizer of index two would have index at most two over its own center, since that center contains $\langle x,Z\rangle$.
Hence no such centralizer exists, and we can replace $11/256$ by $1/27$, again giving $P_4<1/16$.

For $k\ge4$, $P_k\le P_4^{k/4}$.
Indeed take a uniform commuting $k$-tuple and sum the entropies of its restrictions to all four-element index sets.
By the chain rule, conditioning on just the earlier indices in a restriction contributes at least as much as conditioning on all earlier indices.
Thus the sum is at least $\binom{k-1}{3}\log(|G|^k P_k)$ and at most $\binom{k}{4}\log(|G|^4P_4)$.
This proves the claim for $k\ge4$.

\subsection*{Triples}
If $|G'|=2$, the second label commutes with the first with probability at least $1/2$, and the third belongs to both centralizers with probability at least $1/4$.
There is strict improvement at the identity, so $P_3>1/8$.

Suppose first that there is an abelian subgroup $A$ of index three.
It contains $Z$, since otherwise $AZ=G$ would be abelian.
If $A$ is not normal, its distinct conjugates generate $G$, so their intersection is exactly $Z$.
The action on cosets gives $G/Z\simeq\mathfrak S_3$, yielding an abelian subgroup of index two, already excluded.
For $A$ normal put $u=[A:Z]$.
For $x\notin A$ one has $C_x\cap A=Z$, since $G=\langle A,x\rangle$.
Hence $C_x=\langle x,Z\rangle$.
These centralizers are disjoint off $Z$ or coincide, giving $u$ of them.
Counting triples in $A$ and then in these centralizers gives the prime index formula of \cite[Corollary~4.17]{LeSh2026Higher} in this case,
$$
    P_3(G)=\frac{u^3+26u}{(3u)^3}.
$$
Since $3u=n\ge8$, the inequality $P_3>1/8$ holds precisely for $u=3$, and equality is impossible since it would require $19u^2=208$.
The case $u=3$ gives $G/Z\simeq C_3\times C_3$.
Conversely this quotient gives such an $A$ by lifting a subgroup of order three.

It remains to consider groups without abelian subgroups of index at most three and with $|G'|>2$.
Put $\tau=s-z$.
The recurrence gives
\begin{align}
    P_2(G)&\le z+\tau/2+(1-s)/3,\nonumber\\
    P_3(G)&\le zP_2(G)+5\tau/32+(1-s)5/72. \label{eq:triple}
\end{align}
Indeed a centralizer of index three is nonabelian and $1/16<5/72$.
When the classes off $S$ have size at least four, replace $1/3$ and $5/72$ in the last terms by $1/4$ and $1/16$ respectively.
This gives
$$
    P_3(G)\le B(z,s)=z(1/4+s/4+z/2)+5(s-z)/32+(1-s)/16 .
$$
The function increases in both variables.
If $S$ generates $G$, Lemma~\ref{lem:small} gives $P_3\le B(1/16,7/16)=121/1024<1/8$.

Otherwise $s\le1/2$ and \eqref{eq:triple} yields
$$
    P_3(G)\le65/576+25z/96+z^2/2\le287/2304<1/8
    \qquad(n\ge24).
$$
For $\tau=0$ the same two inequalities in \eqref{eq:triple} give at most $65/576$ since $z\le1/8$.
If $n<24$ and $x\in S\setminus Z$, then
\begin{equation}\label{eq:index}
    n/2=[C_x:Z(C_x)]\,[Z(C_x):Z].
\end{equation}
The first factor is at least four and cannot be prime.
The second is at least two because $x\in Z(C_x)$.
Thus $n=16$.
The class sizes divide $n$, giving $P_3\le B(1/16,1/2)=1/8$.
Equality would force $s=1/2$, whence $S=\langle S\rangle$ has index two.

In that case take noncommuting $x,y\in S$ and put $c=[x,y]$.
Every element of $S$ failing to commute with one of them has all its commutators in $\langle c\rangle$ by Lemma~\ref{lem:small}.
If $w\in S$ commutes with both, apply the same observation to $xw$ and then cancel $x$ modulo $\langle c\rangle$.
Thus the image of $S$ in $G/\langle c\rangle$ is central of index at most two.
The quotient is abelian, contradicting $|G'|>2$.
This completes the clique assertions.

\section{The path on three vertices}\label{sec:path}

The mechanism for the path is different.
For example $1/4$ is a limit obtained by taking $d=1,m=2$ and $H$ trivial.
It is also attained by the dihedral group of order sixteen, whose class sizes on the eight central cosets are $1,2,2,2,4,4,4,4$.
We prove that the other limit $1/8$ is impossible.

Suppose throughout this section that $M(G)=1/8$.
Again $G$ has no abelian subgroup of index at most two.
The notation $n,z,j(x),S,s$ is as in Section~\ref{sec:cliques}.

\begin{lemma}\label{lem:div}
    We have $12\mid n$.
\end{lemma}

\begin{proof}
    Counting the choices of two neighbors of a given label on the central cosets gives
    \begin{equation}\label{eq:centralcount}
        \sum_{gZ\in G/Z}[C_g:Z]^2=n^3/8 .
    \end{equation}
    In particular $n$ is even.
    If $3\nmid n$, every square on the left is one modulo three.
    Multiplication by eight would give $8n\equiv n^3\pmod3$, which is impossible.

    To check parity, group the summands into conjugation orbits in $G/Z$.
    If $[C_g:Z]$ is odd, the order $a$ of $gZ$ is odd.
    Put $U=\{u:[g,u]\in Z\}$, the inverse image of the centralizer of $gZ$.
    The homomorphism $U\to Z$ given by $u\mapsto[g,u]$ has kernel $C_g$ and its image has exponent dividing $a$, since $[g,u]^a=[g^a,u]=1$ on $U$.
    Thus $[U:Z]$ is odd and the orbit of $gZ$ has even size.
    The left side of \eqref{eq:centralcount} is even.
    Hence $4\mid n$.
\end{proof}

We next show that small classes cannot interact in either of two ways.
The first would force a large moment on a quotient.

\begin{lemma}\label{lem:pair}
    The elements of $S$ commute pairwise.
\end{lemma}

\begin{proof}
    Otherwise choose noncommuting $x,y\in S$, let $c=[x,y]$ and put $C=C_x\cap C_y$.
    By Lemma~\ref{lem:small}, $c$ is a central involution.
    The four cosets of $C$ have representatives $1,x,y,xy$ by their commutators with $x,y$.
    Thus $G=\langle x,y\rangle C$, and the two factors centralize each other.
    In particular $Z(C)=Z(G)$.

    Let $Q=C/\langle c\rangle$, and let $t(u)$ be the class size in $Q$ of the image of $u\in C$.
    The class size $j_C(u)$ in $C$ is either $t(u)$ or $2t(u)$.
    In $G$ the class of $u$ has size $j_C(u)$, whereas the class of $wu$ for $w=x,y,xy$ has size $2t(u)$.
    Indeed conjugation by $\langle x,y\rangle$ supplies both $w$ and $wc$, and conjugation by $C$ supplies the whole $C$-class of $u$.
    Consequently
    \begin{equation}\label{eq:pair}
        M(G)=\tfrac14 M(Q)+\tfrac3{16}D,\qquad
        D=\E_{u\in C}\frac{\ind_{\{j_C(u)=t(u)\}}}{t(u)^2}.
    \end{equation}
    Since $0\le D\le M(Q)$, we have $2/7\le M(Q)\le1/2$.

    Let $J$ be the inverse image of $Z(Q)$ in $C$.
    The quotient $J/Z(C)$ embeds by commutation into the group of homomorphisms from $C$ to $\langle c\rangle$.
    Thus $[J:Z(C)]$ is a power of two.
    Since $n=4[C:Z(C)]$ is divisible by three, $[Q:Z(Q)]$ is divisible by three.
    Lemma~\ref{lem:high} now forces $Q/Z(Q)\simeq\mathfrak S_3$ and $M(Q)=11/36$.
    Equation~\eqref{eq:pair} gives $D=7/27$.

    On the other hand $D$ is an average over $[C:Z(C)]=6\cdot2^a$ central cosets for some $a$.
    Its summands are zero or $1,1/4,1/9$.
    The cosets contributing $1/9$ lie over the three transpositions in $Q/Z(Q)$.
    They are equally numerous over each transposition by conjugation.
    The sum before division by $6\cdot2^a$ therefore has denominator dividing twelve.
    The reduced denominator of $D$ cannot be divisible by $27$.
\end{proof}

\begin{lemma}\label{lem:three}
    Each element of class size three centralizes $S$.
\end{lemma}

\begin{proof}
    Put $H=\langle S\rangle$, an abelian normal subgroup by Lemma~\ref{lem:pair}.
    Suppose $x\in S$ and $j(y)=3$ with $[x,y]=c\ne1$.
    The map $h\mapsto[h,y]$ on $H$ is a homomorphism into $H$, and its image has size $[H:C_H(y)]$ dividing three since $H$ is normal.
    Thus $c$ has order three.
    The subgroup $K=C_x$ centralizes both conjugates of $x$ and hence $c$.
    Conjugation by $y$ interchanges those conjugates, which commute, and inverts $c$.

    Put $C=C_K(y)$.
    Its index in $K$ is at most three, and $\langle c\rangle$ meets $C$ trivially.
    Hence $K=\langle c\rangle\times C$.
    Since $[G:K]=2$, multiplication gives a surjection
    $$
        \langle c,y\rangle\times C\to G
    $$
    with central kernel.
    For elements in this product the first component of a commutator belongs to $\langle c\rangle$.
    As $\langle c\rangle\cap C=1$, the images commute exactly when both component pairs commute.
    The first factor modulo $\langle y^2\rangle$ is $\mathfrak S_3$ and its commutation table is unchanged on passing to that quotient, since $\langle y^2\rangle$ is central and intersects $\langle c\rangle$ trivially.
    It follows that
    $$
        1/8=M(G)=(11/36)M(C).
    $$
    But $9/22$ is excluded for $M(C)$ by Lemma~\ref{lem:high} and the abelian case.
\end{proof}

\subsection*{Eliminating the remaining class sizes}
Write $\sigma=ns$ and let $a_j$ be the number of central cosets with class size $j$.
Thus $a_1=1$, $a_2=\sigma-1$.
Bounding the contributions of classes of size at least four by $1/16$ gives
\begin{equation}\label{eq:basicpath}
    1/8\le1/16+\frac{3\sigma}{16n}+\frac3{4n}
                  +\frac{7a_3}{144n},
    \qquad 9n\le108+27\sigma+7a_3 .
\end{equation}

\smallskip
\noindent\textit{Case 1. $\sigma=1$.}
If $n\ge36$, \eqref{eq:basicpath} gives $a_3>2n/3$.
A nonnormal centralizer of index three gives a surjection onto $\mathfrak S_3$ by the action on its cosets.
The inverse images of the two three-cycles occupy a third of $G$ and have even class sizes, since the quotient class size divides the original one.
Thus all centralizers of index three are normal.
They contain every Sylow two-subgroup.
The elements of class size three generate $G$ by their number, so a Sylow two-subgroup is central, contradicting $2\mid n$.

By Lemma~\ref{lem:div} it remains to consider $n=12,24$.
For $n=12$ the possible noncentral class sizes are $3,4,6$, since $[C_g:Z]\ge2$ off the center.
Equation~\eqref{eq:centralcount} and $a_3+a_4+a_6=11$ give $12a_3+5a_4=28$, impossible modulo five with $0\le a_3\le2$.
For $n=24$ we need $a_3\ge12$.
Each $C_g/Z$ of index three is a Sylow two-subgroup of $G/Z$, and $g\in Z(C_g)$.
A unique Sylow two-subgroup accounts for at most seven such cosets.
If there are three, their inverse images cannot be abelian.
Otherwise two distinct ones would generate $G$ and their intersection would lie in $Z$, although their images of order eight intersect nontrivially in a group of order $24$.
By conjugacy all three inverse images are nonabelian, so each has center of order at most $2|Z|$.
They account for at most three noncentral cosets.

\smallskip
\noindent\textit{Case 2. $\sigma>1$.}
Put $H=\langle S\rangle$ and $N=C_G(H)$.
Then $H\le Z(N)$ by Lemma~\ref{lem:pair}.
The index $h=[G:N]$ is a power of two greater than one, since $N$ is an intersection of index two centralizers.
Lemma~\ref{lem:three} gives
\begin{equation}\label{eq:inside}
    \sigma+a_3\le n/h .
\end{equation}
Also $n\ge16$ by \eqref{eq:index} since the index two centralizers are nonabelian.
In particular $n\ge24$.

If $h=2$, then $S=Z(N)$ since each element of $Z(N)$ has class size at most two in $G$.
The group $N$ is nonabelian, so $\sigma\le n/8$.
Using \eqref{eq:inside} in \eqref{eq:basicpath} gives
$$
    9n\le108+20\sigma+7n/2\le108+6n .
$$
Thus $n\le36$, with equality requiring the noninteger $\sigma=36/8$.
At $n=24$ either $\sigma=2$ or $\sigma=3$.
An element of $N$ with $G$-class size three has $N$-class size three as $N$ has index two.
If $\sigma=3$, then $[N:Z(N)]=4$ and $a_3=0$.
If $\sigma=2$, that index is six and at most half of $N$ has class size three, so $a_3\le6$.
Both possibilities violate \eqref{eq:basicpath}.

Finally suppose $h\ge4$.
Equations \eqref{eq:basicpath} and \eqref{eq:inside} give
$$
    9n\le108+20\sigma+7n/4\le108+27n/4 .
$$
Thus $n$ is $24,36$ or $48$, and the respective lower bounds on $\sigma$ are $4,8,12$.
It follows that $h=4$ and $H=N$, since $[H:Z]\ge\sigma>n/8$.
Now $H/Z$ is abelian of order $6,9$ or $12$.
Take $x\in H$ of order three modulo $Z$.
For each $g\notin C_x$ the nontrivial $[x,g]$ has order three, since $x^3\in Z$ and $H$ is abelian.
The homomorphism $u\mapsto[u,g]$ on $H$ shows that three divides $[H:C_H(g)]$ and hence $j(g)$.
Such $g$ lie outside $N$, so $j(g)\ge6$.
This improves the estimate on at least half the group from $1/16$ to $1/36$.
Using $s\le1/4$ and bounding all elements of $N\setminus Z$ by $1/4$ gives
$$
    M(G)\le\frac1{16}+\frac3{64}+\frac3{4n}
              -\frac12\left(\frac1{16}-\frac1{36}\right)
          \le\frac{71}{576}<\frac18 .
$$
This last contradiction proves Theorem~\ref{th:holes}.

\begin{remark}
    The two three-vertex examples leave open which connected graphs with at least two edges have all their positive limits attained.
    A matching behaves like a single edge, since its probability is a power of $\cp(G)$.
    The decision procedure treats each prescribed rational value separately.
\end{remark}

\section{Growing samples in Heisenberg groups}\label{sec:tv}

We end with a quantitative test of the edge factor in Theorem~\ref{th:limits}.
Diaconis and Malliaris \cite[Theorem~3.2]{DiMa2021} prove quasirandomness of the Heisenberg commuting graphs in their conjugacy class model.
Here we sample group elements independently, and allow the number of labels to grow with the symplectic dimension.

Use the triples from Section~\ref{sec:joint} over a field $\FF_q$ of prime power order.
Write $V=\FF_q^{2n}$ for the space of the first two coordinates with the standard symplectic form $B$.
For independent uniform $v_1,\ldots,v_k\in V$ define
$$
    A=(B(v_i,v_j))_{i,j=1}^k.
$$
Let $U$ be a uniform alternating matrix of size $k$ over $\FF_q$.
Its entries above the diagonal are independent and uniform.
In characteristic two alternating matrices are symmetric with zero diagonal.
For $q=2$ the sampled commuting graph determines $A$ exactly, since a missing edge means that its entry is one.
In this case the law of $U$ corresponds to the random graph with independent edges of probability $1/2$.

Let $\Delta_{n,k}(q)$ be the total variation distance between the laws of $A$ and $U$.
The counts of matrices $X$ satisfying $XJX^{\mathsf T}=D$ for given alternating matrices $J,D$ have been studied by Wei and Zhang \cite{WeZh2001}.
For uniform alternating ranks see Fulman and Goldstein \cite[Section~5]{FuGo2015}.
We give the count needed here and determine on which ranks the probabilities are in deficit.

\begin{theorem}\label{th:tv}
    For $n\ge1$, $k\ge2$ put $r=\lfloor k/2\rfloor$ and $\alpha_k=\Pr(\operatorname{rank} U=2r)$.
    If $r\le n$, then
    \begin{equation}\label{eq:tvsmall}
        \Delta_{n,k}(q)=
        \alpha_k\left(1-\prod_{j=n-r+1}^{n}(1-q^{-2j})\right).
    \end{equation}
    If $r>n$, then
    \begin{equation}\label{eq:tvlarge}
        \Delta_{n,k}(q)=\Pr(\operatorname{rank} U>2n).
    \end{equation}
    For fixed $q$ the distance has order $\min\{1,q^{k-2n}\}$, with constants depending only on $q$.
    It tends to one if $k-2n\to+\infty$.
    For $q=2$ these assertions hold for the distance between the sampled commuting graph and the independent edge model.
\end{theorem}

\begin{proof}
    Fix an alternating matrix $D$ of rank $2a$ with radical of dimension $t=k-2a$.
    Its probability is zero if $a>n$.
    Otherwise change basis on the $k$ labels so that the form splits into $a$ standard symplectic planes and the radical.
    This change preserves the uniform law of the linear map $\FF_q^k\to V$ sending the coordinate vectors to the $v_i$.

    To embed the planes successively, after $i$ planes there are $q^{2(n-i)}-1$ choices for the first vector of the next plane and $q^{2(n-i)-1}$ choices for its partner.
    Both are taken in the orthogonal complement of the preceding planes.
    Put $b=n-a$.
    The last $t$ vectors must lie in the remaining $2b$-dimensional complement and be mutually orthogonal.
    Denote the probability of mutual orthogonality for $t$ independent uniform vectors there by $I_{b,t}$, allowing zero vectors and repetitions.
    Set $I_{b,0}=I_{b,1}=1$.
    Dividing the count by $q^{2nk}$ and then by the uniform probability $q^{-\binom{k}{2}}$ gives
    \begin{equation}\label{eq:ratio}
        \frac{\Pr(A=D)}{\Pr(U=D)}
          =\left(\prod_{j=b+1}^{n}(1-q^{-2j})\right)q^{\binom t2}I_{b,t}.
    \end{equation}

    For $t=0,1$ the ratio is less than one.
    For $t\ge2$ the first two vectors are orthogonal with probability
    $q^{-1}+(1-q^{-1})q^{-2b}$.
    Each subsequent vector faces at most as many independent linear conditions as there are preceding vectors.
    With $x=q^{-2b}$ it follows that
    $$
        q^{\binom t2}I_{b,t}\ge1+(q-1)x,\qquad
        \prod_{j=b+1}^{n}(1-q^{-2j})\ge1-\frac{x}{q^2-1}.
    $$
    The product of these lower bounds exceeds one, since $0<x\le1$ and
    $(1+x)(1-x/3)>1$ in this range.
    Thus among realizable matrices only those of nullity zero or one have a deficit.
    Total variation is the sum of the deficits relative to the uniform law.
    If $r\le n$ these are precisely the maximal rank matrices.
    If $r>n$ the only deficits occur at unrealizable ranks.
    This proves both formulas.

    For completeness, on $2r$ coordinates
    $$
        \alpha_{2r}=\prod_{i=1}^{r}(1-q^{1-2i}).
    $$
    Indeed the first row off the diagonal must be nonzero.
    After exposing it, change basis among the remaining coordinates to make this row $(1,0,\ldots,0)$.
    The remaining alternating block is still uniform, and expansion along the first row and column reduces invertibility to the last $2r-2$ coordinates.
    Also $\alpha_{2r+1}\ge\alpha_{2r}$ by restriction, so $\alpha_k$ is bounded below by a positive constant.
    In \eqref{eq:tvsmall} the parenthesis lies between $q^{-2(n-r+1)}$ and $q^{-2(n-r+1)}/(1-q^{-2})$.
    In \eqref{eq:tvlarge} the maximal rank event gives a constant lower bound.
    Finally each fixed nonzero vector belongs to $\ker U$ with probability $q^{1-k}$, by change of basis.
    Hence $\E|\ker U|=1+(q^k-1)q^{1-k}<1+q$, and the probability of rank at most $2n$ is at most $(1+q)q^{2n-k}$.
\end{proof}

For $q>2$ passing from commutators to their zero indicators gives an upper bound on the graph distance.
The exact equalities above concern the full commutator matrix in this case.


\begin{thebibliography}{99}
    \raggedright
    \bibitem{Bl2026Words} L. Blanchi (contributor), {\it Word Probabilities and Joint Distributions on Finite Groups}, \href{https://hexagonmath.org/2612.03211v2}{Hexagon 2612.03211v2} (2026).

    \bibitem{Br2023Comm} T. Browning, {\it Limit points of commuting probabilities of finite groups}, Bull. Lond. Math. Soc. {\bf 55} (2023), 1392--1403. Preprint \href{https://arxiv.org/abs/2201.09402v4}{arXiv:2201.09402v4}.

    \bibitem{Ca2026Spectrum} C. Card\'o, {\it Probabilistic equational spectrum, primality and approximation in finite algebras}, \href{https://arxiv.org/abs/2604.08446v1}{arXiv:2604.08446v1} (2026).

    \bibitem{DiMa2021} P. Diaconis and M. Malliaris, {\it Complexity and randomness in the Heisenberg groups (and beyond)}, New Zealand J. Math. {\bf 52} (2021), 403--426. Preprint \href{https://arxiv.org/abs/2107.02923v2}{arXiv:2107.02923v2}.

    \bibitem{Eb2015Comm} S. Eberhard, {\it Commuting probabilities of finite groups}, Bull. Lond. Math. Soc. {\bf 47} (2015), 796--808. Preprint \href{https://arxiv.org/abs/1411.0848v3}{arXiv:1411.0848v3}.

    \bibitem{ErSt1976} P. Erd\H{o}s and E. G. Straus, {\it How Abelian is a Finite Group?} Linear and Multilinear Algebra {\bf 3} (1976), 307--312.

    \bibitem{FuGo2015} J. Fulman and L. Goldstein, {\it Stein's method and the rank distribution of random matrices over finite fields}, Ann. Probab. {\bf 43} (2015), 1274--1314. \href{https://arxiv.org/abs/1211.0504v4}{arXiv:1211.0504v4}.

    \bibitem{KaPrPr2021} D. Kaur, S. K. Prajapati and A. Prasad, {\it Simultaneous Conjugacy Classes as Combinatorial Invariants of Finite Groups}, \href{https://arxiv.org/abs/1905.07957v2}{arXiv:1905.07957v2} (2021).

    \bibitem{LeSh2026Spectrum} V. E. Levit and R. Shwartz, {\it Higher Commutativity in Finite Groups: Exact Asymptotics and Finite Spectrum}, \href{https://arxiv.org/abs/2605.02071v1}{arXiv:2605.02071v1} (2026).

    \bibitem{LeSh2026Higher} V. E. Levit and R. Shwartz, {\it Higher Commutativity in Finite Groups: Rigidity, Extremal Bounds, and Heisenberg-Type Families}, \href{https://arxiv.org/abs/2605.17171v1}{arXiv:2605.17171v1} (2026).

    \bibitem{ReNiEr2012} R. Rezaei, P. Niroomand and A. Erfanian, {\it On the multiple exterior degree of finite groups}, \href{https://arxiv.org/abs/1108.1303v2}{arXiv:1108.1303v2} (2012).

    \bibitem{Sc2026Classes} C. A. Schroeder, {\it Refining invariants of finite groups with class functions}, \href{https://arxiv.org/abs/2609.26464v2}{arXiv:2609.26464v2} (2026).

    \bibitem{ShSi2020} U. B. Sharma and A. Singh, {\it Commuting probability and simultaneous conjugacy classes of commuting tuples in a group}, \href{https://arxiv.org/abs/2002.01253v1}{arXiv:2002.01253v1} (2020).

    \bibitem{ToGi2010} E. Torres-Giese, {\it Higher commutativity and nilpotency in finite groups}, \href{https://arxiv.org/abs/1005.3876v1}{arXiv:1005.3876v1} (2010).

    \bibitem{WeZh2001} H. Wei and Y. Zhang, {\it The number of solutions to the alternate matrix equation over a finite field and a $q$-identity}, J. Statist. Plann. Inference {\bf 94} (2001), 349--358. \href{https://doi.org/10.1016/S0378-3758(00)00265-2}{doi:10.1016/S0378-3758(00)00265-2}.
\end{thebibliography}
\end{document}